\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\DeclareMathOperator{\omi}{omi}
\DeclareMathOperator{\iop}{iop}
\DeclareMathOperator{\riop}{riop}
\DeclareMathOperator{\pop}{pop}
\DeclareMathOperator{\rpop}{rpop}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\begin{document}
\title{Symmetric joint distributions of traversal statistics on di-sk trees}
\hypersetup{pdftitle={Symmetric joint distributions of traversal statistics on di-sk trees},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
A di-sk tree is a binary tree whose nodes are labeled by $\oplus$ or $\ominus$ such that no node has the same label as its right child. These trees are in bijection with separable permutations. For each way to traverse the tree one can count the $\oplus$-nodes that are visited before the first $\ominus$-node. Fu, Lin, and Wang conjectured that three pairs of such statistics have a symmetric joint distribution, in two cases also jointly with the number of $\ominus$-nodes. We prove the three symmetries with generating functions and give a formula for each of the three joint distributions. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A \emph{di-sk tree} is a binary tree whose nodes are labeled by $\oplus$ or $\ominus$ such that no node has the same label as its right child. Every node has a left subtree and a right subtree, which can be empty. The di-sk trees with $n$ nodes are in bijection with the separable permutations of $n+1$ letters \cite{ss,flw}, and their number is the large Schr\"oder number: $1,2,6,22,90,\dots$ for $n=0,1,2,3,4,\dots$

Let $T$ be a di-sk tree. Denote by $\omi(T)$ the number of $\ominus$-nodes of $T$. Fu, Lin, and Wang \cite{flw} studied the number of $\oplus$-nodes that are visited before the first $\ominus$-node when $T$ is traversed in a given order. If there is no $\ominus$-node, this is the number of all nodes. The following four orders are defined recursively.
\begin{center}
\begin{tabular}{lll}
statistic & order & rule\\\hline
$\iop$ & inorder & left subtree, root, right subtree\\
$\riop$ & right inorder & right subtree, root, left subtree\\
$\pop$ & postorder & left subtree, right subtree, root\\
$\rpop$ & right postorder & right subtree, left subtree, root
\end{tabular}
\end{center}
These four statistics have the same distribution on the di-sk trees with $n$ nodes \cite[Theorem~4.1]{flw}. We prove the following theorem.

\begin{theorem}[{Conjecture 4.3 of \cite{flw}}]\label{thm:main}
For every $n$ the following symmetries hold on the di-sk trees with $n$ nodes.
\begin{enumerate}
\item[(a)] The triples $(\omi,\riop,\rpop)$ and $(\omi,\rpop,\riop)$ have the same joint distribution.
\item[(b)] The triples $(\omi,\iop,\rpop)$ and $(\omi,\rpop,\iop)$ have the same joint distribution.
\item[(c)] The pairs $(\riop,\pop)$ and $(\pop,\riop)$ have the same joint distribution.
\end{enumerate}
\end{theorem}

For example, the number of di-sk trees with $3$ nodes, $\riop(T)=i$, and $\pop(T)=j$, for $0\le i,j\le3$, is the entry in row $i$ and column $j$ of the symmetric matrix
\[
 \begin{pmatrix}6&4&1&0\\4&2&1&0\\1&1&1&0\\0&0&0&1\end{pmatrix}.
\]
In part (c) the statistic $\omi$ cannot be included: the triples $(\omi,\riop,\pop)$ and $(\omi,\pop,\riop)$ have different distributions for $n=3$.

The authors of \cite{flw} remark that the conjecture may be provable by a computation of generating functions, as in their proof that $(\omi,\mathrm{top},\rpop)$ and $(\omi,\rpop,\mathrm{top})$ have the same distribution. Here $\mathrm{top}$ belongs to the preorder. We carry this out. They would prefer proofs by involutions. Li, Lin, and Zhao \cite{llz} found an involution for the symmetry of $\mathrm{top}$ and $\rpop$, but we do not know one for any part of Theorem~\ref{thm:main}.

To state the formulas, let $|T|$ be the number of nodes of $T$, and let
\[
 S=\sum_Tz^{|T|}t^{\omi(T)}=1+(1+t)z+(1+4t+t^2)z^2+\cdots.
\]
All sums are over all di-sk trees, including the empty tree. We use the power series
\[
 d=1-z-\frac1S,\qquad A=\frac1{1-xyz},\qquad E(x)=\frac{S}{1+(1-x)zS}.
\]
Let $S_1$ and $E_1(x)$ be the series $S$ and $E(x)$ for $t=1$.

\begin{theorem}\label{thm:formula}
We have
\begin{align}
 \sum_Tz^{|T|}t^{\omi(T)}x^{\riop(T)}y^{\rpop(T)}&=A\,\Bigl(1+\frac{d}{S}\,E(x)E(y)\Bigr),\label{eq:Gf}\\
 \sum_Tz^{|T|}t^{\omi(T)}x^{\iop(T)}y^{\rpop(T)}&=\frac{(1-z)(1-xz)(1-yz)\,A+tz\,\kappa\,E(x)E(y)}{(1-z)(1-xz)(1-yz)-tz},\label{eq:Ff}\\
 \sum_Tz^{|T|}x^{\riop(T)}y^{\pop(T)}&=\frac{(1-xz)(1-yz)\,A+z^2S_1\,E_1(x)E_1(y)}{(1-xz)(1-yz)-z},\label{eq:Hf}
\end{align}
where
\[
 \kappa=d-\frac{z(1-z)(t-d)S}{1+tzS}.
\]
\end{theorem}
As power series in $z$, all denominators here and below have the constant term $1$, so they are invertible. The right sides are symmetric in $x$ and $y$, so Theorem~\ref{thm:main} follows from Theorem~\ref{thm:formula}.

\section{Preliminaries}
Let $S_\oplus$ and $S_\ominus$ be the parts of $S$ that come from the trees whose root has the label $\oplus$ and $\ominus$. We use the same notation for the other generating functions. A nonempty di-sk tree consists of a root, an arbitrary left subtree $L$, and a right subtree $R$ that is empty or has a root with the other label. Hence
\begin{equation}\label{eq:S}
 S=1+S_\oplus+S_\ominus,\qquad S_\oplus=zS(1+S_\ominus),\qquad S_\ominus=tzS(1+S_\oplus).
\end{equation}
It follows that $(1+zS)(1+S_\ominus)=S$ and $(1+tzS)(1+S_\oplus)=S$. We add these equations after multiplication by $1+tzS$ and $1+zS$, and we use $2+S_\oplus+S_\ominus=1+S$. After simplification this gives
\begin{equation}\label{eq:cubic}
 S(1-tz^2S^2)=(1+zS)(1+tzS),
\end{equation}
which is \cite[(4.4)]{flw}. From \eqref{eq:cubic} one obtains
\begin{equation}\label{eq:d}
 d=\frac{tzS(1+zS)}{1+tzS},\qquad\text{and } d=zS\text{ for }t=1.
\end{equation}

Each of the pairs $(\omi,\iop)$, $(\omi,\riop)$, and $(\omi,\rpop)$ has the generating function
\begin{equation}\label{eq:one}
 \sum_Tz^{|T|}t^{\omi(T)}x^{\iop(T)}=\sum_Tz^{|T|}t^{\omi(T)}x^{\riop(T)}=\sum_Tz^{|T|}t^{\omi(T)}x^{\rpop(T)}=E(x).
\end{equation}
This follows from \cite[(4.5)]{flw} and the symmetries of $(\omi,\mathrm{top},\iop)$, $(\omi,\mathrm{top},\riop)$, and $(\omi,\mathrm{top},\rpop)$ proved in \cite{flw}. By \cite[Theorem~4.1]{flw} the statistics $\pop$ and $\rpop$ have the same distribution. So the generating function of $\pop$ is $E_1(x)$ if $t=1$.

Let $a=1/(1-xz)$ and $b=1/(1-yz)$. We have $1/E(x)=1/S+(1-x)z=1/a-d$. We write $X=E(x)$ and $Y=E(y)$. Then
\begin{equation}\label{eq:XY}
 X-a=d\,a\,X,\qquad Y-b=d\,b\,Y.
\end{equation}

If a di-sk tree has no $\ominus$-node, then no node has a right child. So for every $k\ge0$ there is exactly one such tree with $k$ nodes, and all four statistics are $k$ for this tree. The generating function of these trees is $A$ if we mark two of the statistics by $x$ and $y$, and it is $a$ or $b$ if we mark only one of them. We call these trees \emph{positive}. A right subtree of a $\oplus$-node is not positive unless it is empty. If a traversal visits the subtrees in the order $L$, $R$, then nodes of $R$ are counted only if $L$ is positive, and similarly for the other order.

\section{Proof of Theorem~\ref{thm:formula}}
\begin{proof}[Proof of \eqref{eq:Gf}]
Let $G$ be the left side of \eqref{eq:Gf}. Both orders begin with $R$.

Let the root be $\oplus$. If $R$ is empty, then $\riop(T)=\riop(L)+1$, and $\rpop(T)$ is $\rpop(L)+1$ if $L$ is positive and $\rpop(L)$ otherwise. If $R$ is not empty, then it is not positive, so $\riop(T)=\riop(R)$ and $\rpop(T)=\rpop(R)$. Let the root be $\ominus$. If $R$ is positive, then $\riop(T)=|R|$ and $\rpop(T)=|R|+\rpop(L)$. Otherwise $\riop(T)=\riop(R)$ and $\rpop(T)=\rpop(R)$. The generating function of the right subtrees that are not positive is $G_\oplus-(A-1)$ in the last case. By \eqref{eq:one},
\begin{align*}
 G_\oplus&=z\bigl(xyA+x(G-A)+S\,G_\ominus\bigr),\\
 G_\ominus&=tz\bigl(A\,Y+S(G_\oplus-A+1)\bigr).
\end{align*}
We use $G=1+G_\oplus+G_\ominus$ and $A=1+xyzA$. The first equation gives $(1-xz)(G-A)=(1+zS)G_\ominus$, and the second gives $(1+tzS)G_\ominus=tz(AY+S(G-A))$. We eliminate $G_\ominus$. By \eqref{eq:d},
\[
 (1-xz)(G-A)=\frac dS\bigl(AY+S(G-A)\bigr),
\]
that is, $(1/a-d)(G-A)=dAY/S$. Since $1/a-d=1/X$, this is \eqref{eq:Gf}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:Ff}]
Let $F$ be the left side of \eqref{eq:Ff}. The inorder begins with $L$, and the right postorder begins with $R$.

Let the root be $\oplus$. If $R$ is empty, then both statistics increase by one from $L$ to $T$ if $L$ is positive, and they do not change otherwise. If $R$ is not empty, then $\rpop(T)=\rpop(R)$, and $\iop(T)$ is $|L|+1+\iop(R)$ if $L$ is positive and $\iop(L)$ otherwise. Let the root be $\ominus$. Then $\iop(T)=\iop(L)$, and $\rpop(T)$ is $|R|+\rpop(L)$ if $R$ is positive and $\rpop(R)$ otherwise. Let $Y_\oplus$ and $Y_\ominus$ be the parts of $Y=\sum_Tz^{|T|}t^{\omi(T)}y^{\rpop(T)}$ for the two labels of the root. Then
\begin{align}
 F_\oplus&=z\bigl(xyA+(F-A)+xaF_\ominus+(X-a)Y_\ominus\bigr),\label{eq:F1}\\
 F_\ominus&=tz\bigl(bF+X(Y_\oplus-b+1)\bigr)=tz\bigl(bF+X(Y-b-Y_\ominus)\bigr).\label{eq:F2}
\end{align}
For $x=1$ the equation \eqref{eq:F2} is $Y_\ominus=tz(bY+S(Y-b-Y_\ominus))$. By \eqref{eq:XY} and the definition of $d$ we have $bY+S(Y-b)=bY(1+dS)=(1-z)S\,bY$, and hence
\begin{equation}\label{eq:Ym}
 Y_\ominus=\frac{tz(1-z)S}{1+tzS}\,bY.
\end{equation}
We insert \eqref{eq:F1} in $F=1+F_\oplus+F_\ominus$ and use $1+xza=a$ and \eqref{eq:XY}. This gives
\[
 (1-z)(F-A)=a\,F_\ominus+z\,d\,a\,X\,Y_\ominus.
\]
By \eqref{eq:F2} and \eqref{eq:XY} the right side is $tz\,ab\,F+tz\,d\,ab\,XY-z(t-d)\,aX\,Y_\ominus$. With \eqref{eq:Ym} we obtain
\[
 (1-z-tz\,ab)\,F=(1-z)A+tz\,ab\,XY\Bigl(d-\frac{z(1-z)(t-d)S}{1+tzS}\Bigr).
\]
We multiply by $(1-xz)(1-yz)$ and obtain \eqref{eq:Ff}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:Hf}]
Let $t=1$, and let $H$ be the left side of \eqref{eq:Hf}. The right inorder begins with $R$, and the postorder begins with $L$. Let $X_\oplus$ and $X_\ominus$ be the parts of $X=\sum_Tz^{|T|}x^{\riop(T)}$.

Let the root be $\oplus$. If $R$ is empty, then $\riop(T)=\riop(L)+1$, and $\pop(T)$ is $\pop(L)+1$ if $L$ is positive and $\pop(L)$ otherwise. If $R$ is not empty, then $\riop(T)=\riop(R)$, and $\pop(T)$ is $|L|+\pop(R)$ if $L$ is positive and $\pop(L)$ otherwise. The last statement also holds for all $R$, including the empty tree, if the root is $\ominus$. In that case $\riop(T)=\riop(R)$, because $\riop(R)=|R|$ if $R$ is positive. Therefore
\begin{align*}
 H_\oplus&=z\bigl(xyA+x(H-A)+b\,H_\ominus+(Y-b)X_\ominus\bigr),\\
 H_\ominus&=z\bigl(b\,(1+H_\oplus)+(Y-b)(1+X_\oplus)\bigr).
\end{align*}
We add these equations and use $H=1+H_\oplus+H_\ominus$ and $X=1+X_\oplus+X_\ominus$. This gives
\[
 H-A=xz(H-A)+z\,bH+z(Y-b)X.
\]
By \eqref{eq:XY} we have $Y-b=dbY$. We multiply by $1-yz$ and obtain
\[
 \bigl((1-xz)(1-yz)-z\bigr)H=(1-xz)(1-yz)A+z\,d\,XY,
\]
and $d=zS_1$ by \eqref{eq:d}.
\end{proof}

We compared the three formulas with a list of all di-sk trees with at most $5$ nodes, and we checked Theorem~\ref{thm:main} with such a list for at most $8$ nodes.

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{d77f711734b310d3475fde5e71d0fc6226ec7777}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are the following, with some symbols written in ASCII.
{\scriptsize
\begin{verbatim}
theorem omi_riop_rpop (n k a b : Nat) :
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.omi = k /\ T.riop = a /\ T.rpop = b} =
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.omi = k /\ T.rpop = a /\ T.riop = b}

theorem omi_iop_rpop (n k a b : Nat) :
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.omi = k /\ T.iop = a /\ T.rpop = b} =
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.omi = k /\ T.rpop = a /\ T.iop = b}

theorem riop_pop (n a b : Nat) :
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.riop = a /\ T.pop = b} =
  Nat.card {T : Tree // T.IsDisk /\ T.size = n /\ T.pop = a /\ T.riop = b}
\end{verbatim}
}
The type \texttt{Tree} consists of all binary trees with two labels, and \texttt{IsDisk} is the condition on the right children. The statistics are defined by the words of labels that the traversals produce. The formulas of Theorem~\ref{thm:formula} are proved in Lean without division, that is, multiplied by invertible power series, in the theorems \path{riop_rpop_formula}, \path{iop_rpop_formula}, and \path{riop_pop_formula}. In place of $d$ they contain $S$ explicitly. The formal proof does not use results of \cite{flw}: it contains separate proofs of \eqref{eq:one} and of the formula for $\pop$. The file \path{Check/DiskTree.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. We searched the full texts of the three arXiv papers that cite \cite{flw} according to OpenAlex and Semantic Scholar. For a fourth citing paper, on Schr\"oder paths, we saw only the abstract and the list of references.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}